\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage{iftex}
\ifPDFTeX\pdfoutput=1\fi

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{papertext}{encoding=T1}
\UseMicrotypeSet[expansion]{papertext}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\usepackage{orcidlink}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{aliascnt}

\hypersetup{pdfauthor={Kevin Bogner},
  pdftitle={Square-root lower bounds for classical and quantum conditional disclosure of secrets and f-routing}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\one}{\mathrm{Id}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\loss}{\mathcal L}
\newcommand{\cost}{\mathcal P}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}

\title[Square-root bounds for conditional disclosure and $f$-routing]{%
Square-root lower bounds for classical and quantum\\
conditional disclosure of secrets and $f$-routing}
\DeclareRobustCommand{\authoraffiliation}{{\normalfont\small COSIC, KU Leuven, Belgium}}
\DeclareRobustCommand{\authoremail}{{\normalfont\small\texttt{kevin.bogner@kuleuven.be}}}
\author[Kevin Bogner]{Kevin Bogner\,\orcidlink{0009-0003-5167-7177}\\
  \authoraffiliation\\
  \authoremail}

\begin{document}

\begin{abstract}
We prove separate lower bounds on sharing and communication for
conditional disclosure of secrets (CDS) with inner product on $n$-bit
inputs. Even with $10\%$ error in both recovery and privacy, classical
CDS needs $\Omega(\sqrt n)$ shared bits and $\Omega(\sqrt n)$ bits
of communication. For quantum CDS of a bit or qubit we prove the same
bounds on the smaller marginal entropy and total message length in
qubits. One-round $f$-routing needs $\Omega(\sqrt n)$ entanglement
of formation even with unlimited communication. The proof tracks
what a receiver learns about a random bit.
\end{abstract}

\maketitle

\section{Introduction}

Alice holds $x\in\F^n$ and a secret bit $s$. Bob holds $y\in\F^n$.
A referee knows both inputs and should learn $s$ precisely when the
inner product $f(x,y)=x\cdot y$ is one. Alice and Bob can do this
perfectly with a uniform shared string $r\in\F^n$. Alice sends
$u=r+sx$ and Bob sends $v=r\cdot y$. The referee computes
\begin{equation}
 u\cdot y+v=(r+sx)\cdot y+r\cdot y=s\,f(x,y).
\end{equation}
When $f=0$, the referee sees a uniform string $u$ and the bit
$u\cdot y$, regardless of $s$. The protocol uses $n$ shared bits
and sends $n+1$ bits. If we allow errors and stop counting one of
these costs, can the other fall to logarithmic size?

\subsection{Protocols and errors}

In classical CDS~\cite{GIKM}, Alice and Bob share a random tape and
each send one message to the referee without communicating with
each other. In quantum CDS they may share any state $\omega_{LR}$
and send quantum messages~\cite{CDQS}.
Both senders may know $s$. On inputs with $f=1$ (ones), the referee
must recover either bit with error at most $0.1$. On inputs with
$f=0$ (zeros), the joint messages for either bit must be within
distance $0.1$ of a common state depending only on $x,y$. We use
total variation for classical messages and trace distance
$\tfrac12\norm{\rho-\sigma}_1$ for quantum messages. For a qubit
secret at Alice, we compare the decoded channel with the identity
on ones and the message channel with a constant channel on zeros.

In \emph{one-round $f$-routing}~\cite{GH}, Alice holds an unknown
qubit. The parties share $\omega_{LR}$ and exchange simultaneous
quantum messages. Alice must recover the qubit on zeros and Bob
on ones. In both qubit tasks we allow error $0.1$ in diamond norm,
without a factor of $1/2$, so the guarantee includes inputs entangled
with a reference. In disclosure the error bound holds for every
input pair. In routing it suffices to bound the mean over uniform pairs.
Each sender acts on their own input. Both inputs are available for
free at decoding. The shared resource is independent of the inputs
and secret, and the referee has no initial share. We allow
arbitrary finite dimensions, local operations and private randomness.
Logarithms are binary.

\subsection{Separate lower bounds}

Write $H(r)$ for the Shannon entropy of the shared random tape $r$
and $S$ for von Neumann entropy. The entanglement of formation
$E_F(\omega)$ is the infimum, over all pure state decompositions
of $\omega$, of the average entropy of one share. Total communication
is the sum of the logarithms of the two message dimensions.

\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Square-root lower bounds]\label{th:main}
For the inner product of two $n$-bit strings at the errors above,
each lower bound holds even if all other resources are unlimited.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Task & Shared resource & Total communication\\
\midrule
Classical CDS & $H(r)=\Omega(\sqrt n)$ & $\Omega(\sqrt n)$ bits\\
Quantum CDS, bit or qubit & $\min\{S(\omega_L),S(\omega_R)\}=\Omega(\sqrt n)$ & $\Omega(\sqrt n)$ qubits\\
One-round $f$-routing & $E_F(\omega)=\Omega(\sqrt n)$ & Unrestricted\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\end{minipage}

\medskip
In disclosure each resource must grow even if the other is unlimited.
In routing the entanglement bound holds for messages of any length.
With both inputs given to the decoders, two classical bits each way
suffice for perfect routing, as we show in \Cref{sec:traffic}.

The proof of \Cref{th:main} in \Cref{sec:five} compares how much
the receiver learns about a random bit on ones and zeros.
\Cref{lem:info} turns this difference into the five bounds.
We prove the lemma in \Cref{sec:entropy,sec:cost} using the
matrix bound in \Cref{sec:geometry}.

Linear costs suffice at zero error. Alice encrypts the qubit with a
quantum one-time pad and sends it to the referee. The parties disclose
the two key bits using independent copies of the opening protocol~\cite{CDQS}.
Linear entanglement suffices for routing~\cite{upper}. Whether linear
costs remain necessary at error $0.1$ is open.

\subsection{Earlier bounds}

Both quantum tasks admit polynomial-cost protocols for every predicate.
May~\cite{MayHex,May} describes bounded-error quantum CDS using shared
random bits, a quantum message from Alice and a classical message from
Bob. Grinko's preprint~\cite{Grinko} gives perfect routing with
polynomially many Bell pairs and classical bits.

Applebaum and Vasudevan~\cite{AV} asked for an explicit polynomial
communication lower bound for imperfect CDS. Their stated reduction
and the Arthur--Merlin bound of Kominers and Thaler~\cite{KT} already
imply a polynomial bound. We obtain the square-root exponent and
answer the shared randomness question of Hasegawa and
Mataraarachchi~\cite{HM}. For quantum CDS, Girish et al.~\cite{GMOW}
proved a lower bound on the sum of shared and transmitted qubits.
For routing, Hasegawa and Mataraarachchi~\cite{HM} used the rank
method of Asadi, Culf and May~\cite{ACM} to prove a linear bound on
log Schmidt rank when recovery is perfect on one class. With errors
on both classes we improve the logarithmic bound on entanglement
of formation~\cite{lower}.

\section{What does the receiver learn?}\label{sec:proof}

The reductions between qubit disclosure and routing~\cite{ABM,BHMSVY}
suggest a common test. We study the two messages held by the referee
in disclosure and the two registers held by Bob in routing, even when
Alice must recover the qubit. Before decoding, each register comes
from a local operation.

\subsection{One information bound}

Let $s$ be a fair bit. Alice and Bob apply local channels to their
shares of $\omega$ and produce registers $U,V$. For fixed inputs
write
\begin{equation}\label{eq:info}
 \rho_s^{xy}=(\mathcal A_{x,s}\otimes\mathcal B_{y,s})(\omega),
 \qquad
 I_{xy}=S\left(\frac{\rho_0^{xy}+\rho_1^{xy}}2\right)
       -\frac{S(\rho_0^{xy})+S(\rho_1^{xy})}2 .
\end{equation}
The Holevo information $I_{xy}$ is the mutual information between
the bit and $UV$. It lies between zero and one and bounds what any
measurement can learn about $s$. For classical messages $UV$ is
the transcript. Let $H$ be the Walsh matrix, with entries
$H_{xy}=(-1)^{x\cdot y}$, and take $x,y$ independently and uniformly.
\begin{lemma}[Information about a bit]\label{lem:info}
If $|\E_{x,y} H_{xy}I_{xy}|\ge g$ for a fixed $g>0$, then
\begin{equation}
 \min\{S(\omega_L),S(\omega_R)\}=\Omega_g(\sqrt n),
 \qquad \log(\dim U\dim V)=\Omega_g(\sqrt n).
\end{equation}
\end{lemma}
\noindent
The first inequality bounds the sharing before either party acts.
The second bounds the joint size of the two output registers.
The constants depend only on $g$, so the same bounds apply to every
protocol with that much correlation.

\subsection{From one bit to five lower bounds}\label{sec:five}

\begin{proof}[Proof of \Cref{th:main}]
We show that the information $I_{xy}$ satisfies the hypothesis of
\Cref{lem:info} with $g=0.02$. Write $h$ for binary entropy. In each
task we will find error probabilities $p_{xy}$ of mean at most $0.1$
such that
\begin{equation}\label{eq:test}
 I_{xy}\ge 1-h(p_{xy})\quad(f=1),\qquad
 I_{xy}\le h(p_{xy})\quad(f=0).
\end{equation}
On ones the receiver can predict the bit, so the first inequality
follows from Fano's inequality. On zeros we use privacy for disclosure
and the fact that Alice can recover the qubit for routing.

The two inequalities give the correlation we need. For every $x\ne0$,
exactly half the strings $y$ give $x\cdot y=1$. Since $H_{xy}=-1$
on ones and $H_{xy}=1$ on zeros, we obtain
\begin{equation}\label{eq:gap}
 \begin{aligned}
 -\E_{x,y} H_{xy}I_{xy}
   &\ge \Pr[f=1]-\E_{x,y} h(p_{xy})\\
   &\ge (1-2^{-n})/2-h(0.1)\\
   &>0.02 \qquad (n\ge6).
 \end{aligned}
\end{equation}
The second line uses concavity of $h$ and the fact that $h$ increases
up to $1/2$. We now verify the two inequalities in~\eqref{eq:test}.

\smallskip\noindent\emph{Classical and quantum disclosure.}
Let $U,V$ be the two messages and set $p_{xy}=0.1$. On ones the
referee guesses either bit with error at most $0.1$. On zeros the
two message states are each within trace distance $0.1$ of the same
state, so their trace distance is at most $0.2$. By the Fuchs--van de
Graaf inequalities and Uhlmann's theorem~\cite{Wat}, they have
purifications with absolute overlap $c\ge0.8$. The equal mixture of
these pure states has eigenvalues $(1\pm c)/2$. Even with the
purifying register the information is only $h((1-c)/2)\le h(0.1)$.
Discarding the register cannot increase the information.

Thus \Cref{lem:info} bounds both the smaller marginal entropy and
the total message length in quantum CDS. The same proof covers
classical CDS by writing the messages as diagonal states and giving
each party a copy of the shared tape. Both marginal entropies then
equal $H(r)$. For a qubit secret, encode a bit in the computational
basis and measure in that basis after decoding. The diamond error
bound gives error at most $0.05$ on ones and trace distance at most
$0.05$ from the common output of the constant channel on zeros.
This proves all four disclosure bounds.

\smallskip\noindent\emph{One-round routing.}
We test the router with a fair bit in the computational basis on ones
and in the basis $\ket{\pm}=(\ket0\pm\ket1)/\sqrt2$ on zeros.
The designated receiver measures the recovered qubit in the same
basis. The failure probability is at most half the diamond error
on each input pair, so its mean is at most $0.05$.

Fix the decoders and any decomposition of $\omega$ into pure states.
The test's failure probability is linear in the shared state. By
Markov's inequality, components of total weight at least $1/2$ have
mean failure at most $0.1$. Fix one such component and let $p_{xy}$
be its failure probability on the input pair $(x,y)$.

For the information $I_{xy}$ we use the computational basis on
\emph{every} input pair. Bob holds Alice's message $U$ and his own
retained register $V$. Both come from local operations before the
exchange, as required in~\eqref{eq:info}. On ones Bob decodes the
bit with error $p_{xy}$. On zeros we use Alice's ability to predict
the outcome in the other basis.

To compare the bases, prepare a Bell pair and route one half.
Measuring the reference in either basis prepares the corresponding
test. Write $Z$ and $X$ for the outcomes in the computational and
$\ket\pm$ bases, respectively, and $A$ for Alice's registers after
the exchange. The uncertainty relation with quantum memory~\cite{Berta}
gives, on zeros,
\begin{equation}
 I_{xy}=1-S(Z\mid UV)\le S(X\mid A)\le h(p_{xy}).
\end{equation}
The last inequality follows from Fano's inequality because Alice
predicts $X$ with error $p_{xy}$. This verifies~\eqref{eq:test}
for the chosen component.

By~\eqref{eq:gap} and \Cref{lem:info}, each such component has
entanglement at least $c_0\sqrt n$ for the same constant $c_0>0$
and all sufficiently large $n$. These components carry at least half
the weight in every decomposition. Taking the infimum gives
$E_F(\omega)\ge c_0\sqrt n/2$, the fifth bound.
\end{proof}

\subsection{Why routing communication is unrestricted}\label{sec:traffic}

In disclosure both registers $U,V$ cross to the referee. In routing
only $U$ travels to Bob. The register $V$ stays with him, and his
outgoing message goes to Alice. Thus the bound on $\log(\dim U\dim V)$
in \Cref{lem:info} counts Bob's memory together with Alice's message.

With both inputs supplied at decoding, four classical bits suffice
for perfect routing if the parties share enough entanglement.
Give Alice and Bob two Bell pairs for every possible row $z\in\F^n$.
Alice teleports the input through the first pair in row $x$ and sends
her two correction bits~\cite{teleportation}. Simultaneously, Bob
measures his two halves in the Bell basis in every row $z$ with
$f(z,y)=0$. He sends the bitwise XOR of all his two-bit outcomes,
using $00$ for an empty set.

If $f(x,y)=1$, Bob left row $x$ untouched and uses Alice's bits to
recover the qubit. If $f(x,y)=0$, Bob's measurement in row $x$
teleports it back through the second pair. Alice can reproduce every
other outcome in the XOR by measuring her halves of the unused pairs
in the same Bell basis. The outcomes agree because the Bell basis is
real. She cancels them, recovers Bob's two bits for row $x$ and undoes
both teleportation corrections. If the parties must also send $x,y$,
this protocol uses $2n+4$ classical bits.

\section{From information to the Walsh matrix}\label{sec:entropy}

The two senders act locally, but computing the entropy of their
joint message can mix $x$ and $y$. We keep the inputs separate by
estimating entropy with local changes of basis. We then amplify
the correlation in \Cref{lem:info} to approximate the whole
Walsh matrix.

\subsection{Separation and error}

For a table $M$ of matrices on a product space of dimension $D$,
let $r(M)$ be the least number of terms in
\begin{equation}\label{eq:rank}
             M_{xy}=\sum_{i=1}^{r(M)} A_i(x)\otimes B_i(y).
\end{equation}
This is the rank after grouping $x$ and both indices of the first
matrix against $y$ and both indices of the second. The factors
may be arbitrary complex matrices. Ranks are subadditive under
sums and submultiplicative under tensor products. In each cell we
measure error by
\begin{equation}\label{eq:loss}
 \loss(T)=\tau\sqrt{|T|},\qquad \tau T=\Tr(T)/D,\qquad
 |T|=\sqrt{T^*T}.
\end{equation}
The loss $\loss$ averages the square roots of the singular values,
so a few large errors matter little. It multiplies on tensor
products and satisfies $\loss(cT)=\sqrt{|c|}\loss(T)$. To prove
subadditivity, write $\sigma_i$ for the singular values. For $u>0$,
\begin{equation}
 \sum_i\min\{\sigma_i(T),u\}
 =\min_{T=J+F}\big(u\rank J+\norm F_1\big).
\end{equation}
To attain the minimum, put the terms of the singular value decomposition
with $\sigma_i(T)>u$ in $J$ and the rest in $F$. Restricting to the
kernel of $J$ gives the reverse bound by the min--max principle.
Adding decompositions proves subadditivity for the
truncated sum. Integrating against $du/(4D u^{3/2})$ gives
subadditivity for $\loss$.

\begin{lemma}[Matrix Walsh bound]\label{lem:walsh}
Write $\one$ for the identity. There is an absolute $\delta>0$
such that in every dimension
\begin{equation}
 \E_{x,y}\loss(M_{xy}-H_{xy}\one)\le\delta
 \quad\Longrightarrow\quad \log r(M)=\Omega(\sqrt n).
\end{equation}
\end{lemma}
\noindent
We prove the lemma in \Cref{sec:geometry}. The dimension
independence matters because the messages can be arbitrarily large.

\subsection{Estimating entropy without diagonalizing the state}

For a state $P$ put $T=DP$. Our goal is to estimate the entropy
deficit $a(P)=\log D-S(P)=\tau(T\log T)$. Suppose $P$ is uniform
on a subspace of dimension $D/2^k$. Its deficit is $k$. Averaging
$2^j$ independently rotated copies of $T$ leaves most directions empty
for $j\ll k$. For $j\gg k$ the average is close to the identity in
normalized mean square. We can estimate $k$ by counting the scales
before this transition.

Choose a positive integer $m$ with $\norm T_\op\le 2^m$, where
$\norm T_\op$ is the largest singular value. Take
independent product unitaries $W_{j\ell}$, each given by random
signs followed by a uniform permutation of the basis on each side.
At scale $j$ subtract the average of $2^j$ copies from the identity,
then sum over scales,
\begin{equation}\label{eq:est}
 \mathcal T_j(T)=2^{-j}\sum_{\ell=1}^{2^j}W_{j\ell}TW_{j\ell}^*,
 \qquad Z(T)=m\one-\sum_{j=0}^{m-1}\mathcal T_j(T).
\end{equation}
The signs remove off-diagonal entries in expectation and the
permutations average the diagonal. Thus $\E WTW^*=(\tau T)\one$
and $\E Z(T)=0$. Even so, for every state $P$ we have
\begin{equation}\label{eq:accuracy}
                 \E\loss\big(Z(T)-a(P)\one\big)=O(1).
\end{equation}
The loss stays bounded because a few large singular values can
account for the entire difference in trace.

To prove~\eqref{eq:accuracy}, let $Q_j$ keep the eigenvalues
of $T$ at most $2^j$ and set $R_j=T-Q_j$. Replacing the small
part by its mean and dropping the large part gives the scalar
\begin{equation}
 m-\sum_j\tau Q_j=\sum_j\tau R_j
                 =\tau\big(T\lceil(\log T)_+\rceil\big).
\end{equation}
Each eigenvalue $\lambda$ contributes its weight once per scale
with $2^j<\lambda$. We take the contribution at zero to be zero.
This scalar differs from $a(P)$ by at most two since rounding costs
at most $\tau T=1$ and $-\lambda\log\lambda\le1$ on $[0,1]$.
For the fluctuations
$L=\sum_j(\mathcal T_j(Q_j)-(\tau Q_j)\one)$, independence gives
\begin{equation}
 \E\tau L^2\le\sum_j 2^{-j}\tau Q_j^2\le 2\tau T=2 .
\end{equation}
Indeed $\sum_{2^j\ge\lambda}2^{-j}\le 2/\lambda$ for $\lambda>0$.
Thus $\E\loss(L)\le 2^{1/4}$. For the large eigenvalues,
subadditivity gives
\begin{equation}
 \loss\left(\sum_j\mathcal T_j(R_j)\right)
     \le\sum_j2^{j/2}\tau\sqrt{R_j}=O(1).
\end{equation}
Here $\sum_{2^j<\lambda}2^{j/2}=O(\sqrt\lambda)$, so each eigenvalue
costs $O(\lambda)$ before averaging. This proves~\eqref{eq:accuracy}.

\subsection{Amplifying one bit of information}

The estimation error is constant and could hide the entire bit.
We express $I_{xy}$ as a difference of entropy deficits and take
tensor products to make the difference large before estimating it.
Let $\bar\rho=(\rho_0+\rho_1)/2$ in each cell. Put a copy of the
secret on Alice's side in $P$ and an independent bit there in $Q$,
\begin{equation}\label{eq:pair}
 P=\tfrac12(\rho_0\oplus\rho_1),\qquad
 Q=\tfrac12(\bar\rho\oplus\bar\rho),\qquad
 a(P)-a(Q)=I_{xy}.
\end{equation}
The entropy of the extra bit cancels in the difference. Write $D$
for the dimension including this bit and $\mu=\E H_{xy} I_{xy}$.

We claim that $|\mu|\ge g$ forces $b=\Omega_g(\sqrt n)$ whenever
the growing integer $b$ meets two conditions. First,
$D\norm P_\op,D\norm Q_\op\le 2^b$ in every cell. Second, each
table admits an approximation of rank $2^{O(b)}$ with mean trace
norm error at most $b^{-2}$. \Cref{sec:cost} will verify
these conditions for each cost.

For independent uniform shifts $u,v\in\F^n$, look up the pair
$P,Q$ at $(x+u,y+v)$. Swap the two matrices if the sign
\begin{equation}
  q=H_{xy}H_{x+u,y+v}=(-1)^{x\cdot v+u\cdot y+u\cdot v}
\end{equation}
is negative. For fixed shifts this selection costs at most a factor
four in rank, since each selector $(1\pm q)/2$ is a sum of two
products. The signed difference $q I_{x+u,y+v}$ has mean
$\mu H_{xy}$ for every fixed $(x,y)$.

Repeat with $k$ independent shifts. Tensor the first members of
the pairs to obtain $P'$, and the second members to obtain $Q'$.
Entropy adds, so $(a(P')-a(Q'))/k$ averages $k$ independent
numbers in $[-1,1]$. Its expected absolute deviation from
$\mu H_{xy}$ is at most $1/\sqrt k$. Apply~\eqref{eq:est} with
$m=kb$ and use the same unitaries in all cells. For the table
\begin{equation}
        M_{xy}=\frac{Z(D^k P')-Z(D^k Q')}{k\mu}
\end{equation}
the expected loss from $H_{xy}\one$ is $O_g(k^{-1/4}+k^{-1/2})$.
The first term comes from taking the square root of the scalar
deviation. The second comes from dividing the two estimates
in~\eqref{eq:accuracy} by $k\mu$. Fix $k$ large enough to make
the loss in expectation less than $\delta/2$.

Now substitute the low-rank approximations before taking products.
The expected trace norm error in either product is at most
$(1+2b^{-2})^k-1=O_k(b^{-2})$ by expanding in the errors and
using independent shifts. The factor two allows selection of either
matrix. Each average in~\eqref{eq:est} contracts trace norm. After
the factor $D^k$ cancels the normalized trace, the $kb$ averages
therefore contribute $O_g(1/b)$ in mean normalized trace norm.
Since $\loss(T)\le\sqrt{\tau|T|}$, the extra loss tends to zero.
Some choice of shifts and unitaries meets \Cref{lem:walsh}.
The resulting table has rank $2^{O_g(b)}$ by~\eqref{eq:rank},
since all $2^{kb}-1$ conjugations act locally. This proves the
claimed bound on $b$.

\section{Charging each resource separately}\label{sec:cost}

To finish \Cref{lem:info}, we check the two conditions on
the states in~\eqref{eq:pair} twice. Short messages give the
eigenvalue bound, so we approximate the tables by ones of low rank.
Small shared entropy lets us bound the rank, so we adjust the
eigenvalues.

\subsection{Short messages}

Let $D=2\dim U\dim V$ and take $b=\lceil\log D+\log(n+1)\rceil$.
The largest eigenvalue of any state is at most one. To control rank,
fix $s$ and purify $\omega$ to a vector $\psi$. Each entry of
$\rho_s^{xy}$ has the form
\begin{equation}
 \langle\psi|(A_x\otimes B_y)|\psi\rangle
       =\langle u_x,v_y\rangle .
\end{equation}
Here $A_x,B_y$ are the images of local matrix units under the adjoint
channels. They are contractions, so applying $A_x^*$ and $B_y$
separately to $\psi$ gives vectors of norm at most one. The vector
$u_x$ depends only on $x$ and the indices of $U$, and $v_y$ only
on $y$ and the indices of $V$.

For a standard complex Gaussian vector $z$, the product
$\langle u_x,z\rangle\langle z,v_y\rangle$ has the required mean
and variance at most one by the Gaussian fourth moment formula.
It gives one term in~\eqref{eq:rank} when we use the same $z$ for
all entries. Averaging $r$ independent samples gives expected squared
Frobenius error at most $D^2/r$ in each cell, hence expected trace
norm error at most $D^{3/2}/\sqrt r$. Take $r=\lceil D^3 b^4\rceil$
and fix samples for each bit with mean error at most $b^{-2}$.
The two block matrices in~\eqref{eq:pair} inherit this accuracy and
have approximants of rank at most $2r$. Thus
$\log D+\log(n+1)=\Omega_g(\sqrt n)$, as required.

\subsection{Small shared entropy}

Put $E=\min\{S(\omega_L),S(\omega_R)\}$. We may change each
$\rho_s^{xy}$ by a sufficiently small constant in trace distance.
Indeed $I_{xy}$ equals one minus the conditional entropy of the bit
given the messages. Its continuity bound depends only on the bit
dimension~\cite{Winter}, so we can retain correlation at least $g/2$.
Purify $\omega$ on the side opposite the smaller entropy and ignore
the new register. Retain the Schmidt terms whose probabilities
$\lambda_i$ satisfy $-\log\lambda_i\le E/\eta$ and renormalize.
Markov's inequality bounds the omitted mass by $\eta$, hence the
trace distance by $\sqrt\eta$. For sufficiently small fixed $\eta$
we now have a pure state of Schmidt rank $d\le 2^{E/\eta}$.
Expanding its density matrix in Schmidt coordinates gives $d^2$
product terms, even after any local channels.

Even one sender can prepare a state with arbitrarily large dimension
and a single heavy eigenvalue. We spread its weight over many copies
while losing arbitrarily little information. The discarded environment
already knows, approximately, which range an eigenvalue lies in.
Fix Alice's input $x$ and dilate her two channels to isometries with
a common environment. Write the image of Schmidt vector $i$ as a
matrix $A_{si}$ with rows in the message and columns in the
environment. Choose row and column bases that diagonalize
\begin{equation}
 L=\frac1{2d}\sum_{s,i} A_{si}A_{si}^*,\qquad
 R=\frac1{2d}\sum_{s,i} A_{si}^*A_{si}.
\end{equation}
These are density matrices. Denote their positive eigenvalues by
$l_a,r_c$. For fixed $s$ give $(a,c)$ probability
$\sum_i\lambda_i |A_{si}(a,c)|^2$, using the renormalized
probabilities. The two eigenvalues typically have similar sizes,
\begin{equation}\label{eq:tail}
       \Pr\big[|\log l_a-\log r_c|\ge t\big]\le 4d\,2^{-t}.
\end{equation}
Indeed, for fixed $c$ project onto the rows with $l_a\le 2^{-t}r_c$.
Since $A_{si}A_{si}^*\le 2dL$, the squared operator norm after
projection is at most $2d\,2^{-t}r_c$. This bounds the squared
length of the projected column. Sum over $c$ and use the adjoints
for the reverse inequality.

Partition the negative logarithms into intervals $[j,j+w)$ of
integer width $w$, using a random integer offset modulo $w$.
Two numbers at distance $t$ are separated with probability at most
$(t+1)/w$. Integrating~\eqref{eq:tail} bounds the mean distance by
$O(1+\log d)$. Thus for $w=O_g(1+\log d)$ we can make the sum of
the two separation probabilities small enough for both secrets
with one offset. Dephase the message between intervals, keeping
only the diagonal blocks. To see why this changes little,
compare copying the interval label from the message and copying it
from the environment, then discarding the copy and the environment.
The first operation dephases the message and the second leaves it
unchanged. The two purifications have overlap equal to the probability
that the labels agree. If the mismatch probability is $\varepsilon$,
their trace distance is at most $\sqrt{2\varepsilon}$. Repeat on Bob's
side and add the two errors by the triangle inequality.

Finally choose a nonnegative integer $J$ at least as large as every
occupied left endpoint $j$ on Alice's side over all inputs. In block
$j$ append a maximally mixed register of size $2^{J-j}$. This splits
a weight of size $2^{-j}$ into weights of size $2^{-J}$. The receiver
can append or discard the register given the block, so the information
is unchanged. Pad to dimension $D_A=2^{J+w}$.
This suffices since each row in the block has $l_a>2^{-j-w}$ and
$\Tr L=1$. The resulting channel satisfies
\begin{equation}
 \norm{\mathcal A'_{x,s}(\one_d)}_\op
     \le \max_j \frac{2d\,2^{-j}}{2^{J-j}}
     =\frac{2d\,2^w}{D_A}.
\end{equation}
Indeed before appending the register the output on $\one_d$ is
bounded by $2dL$ on each block. Repeat on Bob's side with dimension
$D_B$. Since the shared state is bounded by the identity, the two
channel estimates give $D\norm P_\op,D\norm Q_\op\le 2^{O_g(1+E)}$
for $D=2D_A D_B$. Both table ranks are at most $2d^2$. We can therefore
take $b=O_g(1+E+\log(n+1))$. Since $\log(n+1)=o(\sqrt n)$,
this proves the remaining claim of \Cref{lem:info}.\qed

\section{Why the square root appears}\label{sec:geometry}

We prove \Cref{lem:walsh} by adapting the rectangle argument
of Kominers and Thaler~\cite{KT} to matrices of arbitrary size.
A short product expansion lets us build a Walsh phase cheaply.
Three such phases let us exchange two $n$-bit strings. The distance
each string must travel then gives a lower bound. Related scalar
rigidity results appear in~\cite{CQW,W}.

\subsection{The geometric input}

Place the indices of an array, or tensor, at points of the plane.
A wire of dimension $d$ is an identity matrix with an index at
each end. We use the following consequences of the tensor geometry
theorems of OpenAI~\cite{ATG}. There is a cost $\cost$, the
supremum of the ordinary complex spectral values on the whole plane,
with three properties. We set $\cost(0)=-\infty$.
\begin{itemize}
\item A wire of length $\ell$ costs $\ell\log d$. Costs are
subadditive under tensor products. Any linear map on the indices at
one point is free. We can create a tensor at one point and move its
indices using wires.
\item On sites of convex hull half-perimeter $p$, a sum of $N$
tensors costs at most the largest cost plus $p\log N$.
\item If $Y$ is a product of wires of total cost $c$ and $Z$ has
absolute Frobenius cosine $\gamma>0$ with $Y$, then
\begin{equation}\label{eq:cosine}
 \cost(Z)\ge c-p\log(1/\gamma^2),\qquad
 \gamma=\frac{|\Tr(Z^*Y)|}{\norm Z_F\norm Y_F}.
\end{equation}
\end{itemize}
In particular, when the sites stay fixed and the relative
Frobenius error tends to zero, the cost is at least $c-o(1)$.
Taking the supremum over the whole plane makes the cost invariant
under translations and reflections.

\subsection{A short horizontal wire}

Use a rectangle of height one and width $w=1/\sqrt n$. Place two
copies of $x$ at the left corners and two copies of $y$ at the right
corners. Place the two indices of Alice's matrix at the left
midpoint and Bob's at the right. For a table $M$ put the entry
$(M_{xy})_{ij}$ at these labels and put zero when the two copies
of a label disagree. Here $i,j$ each consist of an Alice part and
a Bob part. Write $\cost_0(M)$ for the cost at these sites.

Suppose $\log r(M)<\sqrt n/100$. Set $R=H\one-M$. One horizontal
wire carries the summation index in~\eqref{eq:rank}.
The midpoints send four $n$-bit labels a distance $1/2$ each.
For $H\one$, we can generate the corner labels and sign at the
center and the two identities at their own midpoints. Thus
\begin{equation}\label{eq:horizontal}
 \begin{aligned}
 \cost_0(M)&\le 2n+w\log r(M)<2n+1/100,\\
 \cost_0(H\one)&\le 2n\sqrt{1+w^2}\le 2n+1,\\
 \cost_0(R)&\le 2n+3 .
 \end{aligned}
\end{equation}
The last line uses $p=1+w\le 2$. The choice of width makes
$nw^2=1$. A diagonal costs a constant more than a vertical wire
for an $n$-bit label, while the horizontal wire costs only
$(\log r(M))/\sqrt n$.

\subsection{Separating two kinds of error}

Take $t$ independent copies. The concatenated inputs $X,Y$ have
length $m=nt$, and the matrix dimension is $D^t=2^q$. Expand
$(M+R)^{\otimes t}=H_m\one$, where $H_m$ is the Walsh matrix on
$m$ bits. Let $P$ be the sum of terms with at most $\alpha t$
factors $R$. Choose $0<\alpha<1/2$ with
$3\alpha+2h(\alpha)<1/100$. There are at most $2^{t h(\alpha)}$
retained terms. By~\eqref{eq:horizontal} and the sum rule,
\begin{equation}
 \cost_0(P)\le 2m+t(1/100+3\alpha+2h(\alpha))\le 2m+t/50.
\end{equation}
We add these terms while the matrix indices are still at the
midpoints. The price of the sum is therefore independent of $D$.

Choose $\delta$ so that $4\delta^\alpha\le 2^{-12}$.
The mean loss of $M$ is at most $1+\delta\le2$. By independence
and multiplicativity, the discarded terms have total mean loss at
most $4^t\delta^{\alpha t}\le2^{-12t}$. Split off the singular
values of the remainder above $2^{-t}$ in each cell. This gives
\begin{equation}\label{eq:split}
 H_m\one=P+J+F,\qquad
 \sum_{X,Y}\rank J_{XY}\le 2^{2m+q-10t},\qquad
 \norm{F_{XY}}_\op\le 2^{-t}.
\end{equation}
Indeed each singular value moved into $J$ contributes at least
$2^{-t/2-q}$ to the loss in its cell. We can afford to keep $J$
because the sum of its ranks is small.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  wire/.style={line width=.85pt,black},
  heavy/.style={line width=1.5pt,black},
  dot/.style={circle,fill=black,inner sep=1.45pt}]
 \foreach \x in {0,4.35}{
  \begin{scope}[xshift=\x cm]
   \draw[thin,gray!60,dashed] (-.88,-.75) rectangle (.88,.75);
   \foreach \u/\name in {-.88/X,.88/Y}{
    \node[dot,label=above:$\name$] at (\u,.75) {};
    \node[dot,label=below:$\name$] at (\u,-.75) {};
   }
   \node[dot,label=right:$i$] at (0,1.56) {};
   \node[dot,label=right:$j$] at (0,-1.56) {};
  \end{scope}
 }
 \foreach \u in {-.88,.88}{
  \draw[wire] (\u,.75)--(\u,-.75);
  \draw[wire] (0,1.56)--(\u,0)--(0,-1.56);
  \node[dot] at (\u,0) {};
 }
 \draw[heavy] (-.88,0)--(.88,0);
 \node[above] at (0,0) {$r(M)$};
 \node at (0,-2.05) {Local products};
 \begin{scope}[xshift=4.35cm]
  \foreach \v in {1,-1}{
   \draw[wire] (-.88,.75*\v)--(0,.375*\v)--(.88,.75*\v);
   \draw[wire] (0,1.56*\v)--(0,.375*\v);
   \node[dot] at (0,.375*\v) {};
  }
  \draw[heavy] (0,-.375)--(0,.375);
 \node[right] at (0,0) {$\sum\!\rank J_{XY}$};
  \node at (0,-2.05) {Rank factorization};
 \end{scope}
 \begin{scope}[xshift=8.95cm]
  \foreach \v in {-1.5,-.5,.5,1.5}{
   \draw[gray!60,dashed] (-.88,\v)--(.88,\v);
   \foreach \u in {-.88,.88}{\node[dot] at (\u,\v) {};}
  }
  \draw[thin,gray!60,dashed] (-.88,-1.5)--(-.88,1.5) (.88,-1.5)--(.88,1.5);
  \draw[wire] (-.88,-1.5)--(.88,1.5);
  \draw[heavy,preaction={draw=white,line width=3pt}] (.88,-1.5)--(-.88,1.5);
  \node[left] at (-.88,-1.5) {$X$};
  \node[left] at (-.88,1.5) {$Y$};
  \node[right] at (.88,-1.5) {$Y$};
  \node[right] at (.88,1.5) {$X$};
  \node at (0,-2.05) {Three layers};
 \end{scope}
\end{tikzpicture}
\caption{Left, one copy of $M$ uses a short horizontal wire.
Middle, the correction $J$ uses a short vertical wire.
Right, three controlled additions exchange the corner labels.
We omit the three independent identity wires in the last drawing.}\label{fig:rectangles}
\end{figure}

\subsection{Moving the matrix indices}

Place the row and column indices at $(0,B/2)$ and $(0,-B/2)$,
where $B=100(1+\log D)$ and the rectangle is centered at the
origin. The left drawing in \Cref{fig:rectangles} moves the
indices of $P$ along four segments of length $\sqrt{B^2+w^2}/2$.
Since $q=t\log D$, we get
\begin{equation}
 \begin{aligned}
 \cost(P)&\le 2m+t/50+q\sqrt{B^2+w^2}\\
         &\le 2m+Bq+t/40 .
 \end{aligned}
\end{equation}
The long vertical distance makes the extra cost $qw^2/(2B)$ small
even for huge matrices.

For $J$ collect the top and bottom indices at $(0,\pm1/4)$ as in
the middle drawing. The matrix between these points is the direct
sum of $J_{XY}$ over $(X,Y)$. Its rank is the sum in~\eqref{eq:split},
so a wire of length $1/2$ carries a rank factorization. Including
the four corner indices and the two matrix indices costs
\begin{equation}
 \begin{aligned}
 \cost(J)&\le m\sqrt{1+4w^2}+(B-1/2)q+(2m+q-10t)/2\\
         &\le 2m+Bq-3t .
 \end{aligned}
\end{equation}
Adding $P$ and $J$ now costs only $O(B)$ extra, independent of $t$.

\subsection{Three controlled additions}

Read the tensor from bottom to top as a block diagonal matrix.
By~\eqref{eq:split}, $P+J$ differs in operator norm by at most
$2^{-t}$ from the gate that multiplies by $(-1)^{X\cdot Y}$ and
leaves the matrix index unchanged. Apply the normalized Walsh
transform to the two right corners. For fixed $X$ the entry from
$Y$ to $Y'$ becomes, for the ideal gate,
\begin{equation}
 2^{-m}\sum_{z\in\F^m}(-1)^{(Y+X+Y')\cdot z}
     =\mathbf 1_{\{Y'=Y+X\}}.
\end{equation}
These local unitaries turn the phase into addition of $X$ to $Y$.
Stack three layers, reflecting the middle one left to right.
The ideal action is
\begin{equation}
 (X,Y)\longmapsto(X,X+Y)\longmapsto(Y,X+Y)\longmapsto(Y,X).
\end{equation}
The two labels cross. Each layer has its own independent vertical
identity wire of length $B$. Contracting adjacent corners is local.
The operator norm error is at most $(1+2^{-t})^3-1$ by expanding
the product, with identities on the unused registers. Since the
ideal map is unitary, the relative Frobenius error also tends to
zero.

Call the resulting tensor $Z$. The two crossed wires have length
$\sqrt{9+w^2}$ each. Fix $n,D$ and let $t$ grow. The sites stay
fixed and the cosine tends to one, so~\eqref{eq:cosine} gives
\begin{equation}
 \begin{aligned}
 \cost(Z)&\ge 2m\sqrt{9+w^2}+3Bq-o(1)\\
         &\ge 6m+3Bq+2t/7-o(1).
 \end{aligned}
\end{equation}
Here $mw^2=t$ and $\sqrt{9+w^2}+3<7$. The three layers together
cost at most $6m+3Bq+3t/40+O(B)$. Letting $t$ grow gives a
contradiction. This proves \Cref{lem:walsh}.\qed

\section*{Disclosure of AI use}

I have worked on these lower bounds throughout 2026. Kominers and
Thaler's Hexagon paper~\cite{KT} was the starting point for this proof.
OpenAI's Codex helped develop the proofs, wrote this draft and
formalized the three numbered results in Lean.
The Lean formalization is at \url{https://github.com/kevinbogner/sqrt-CDS}.

\providecommand{\etalchar}[1]{$^{#1}$}


\begin{thebibliography}{GMOW25}

\bibitem[ABM{\etalchar{+}}24]{ABM}
R. Allerstorfer, H. Buhrman, A. May, F. Speelman, and P. Verduyn Lunel,
\href{https://arxiv.org/abs/2306.16462}{\emph{Relating non-local quantum computation to information theoretic cryptography}},
Quantum \textbf{8} (2024), 1387.

\bibitem[AV18]{AV}
B. Applebaum and P. N. Vasudevan,
\href{https://eprint.iacr.org/2018/1169}{\emph{Placing conditional disclosure of secrets in the communication complexity universe}},
Cryptology ePrint Archive, Report 2018/1169.

\bibitem[ACM25]{ACM}
V. R. Asadi, E. Culf, and A. May,
\href{https://arxiv.org/abs/2402.18647}{\emph{Rank lower bounds on non-local quantum computation}},
in \emph{16th Innovations in Theoretical Computer Science Conference},
LIPIcs \textbf{325} (2025), 11:1--11:18.

\bibitem[AKL{\etalchar{+}}25]{CDQS}
V. R. Asadi, K. Kuroiwa, D. Leung, A. May, S. Pasterski, and C. Waddell,
\href{https://arxiv.org/abs/2404.14491}{\emph{Conditional disclosure of secrets with quantum resources}},
Quantum \textbf{9} (2025), 1885.

\bibitem[BBC{\etalchar{+}}93]{teleportation}
C. H. Bennett, G. Brassard, C. Cr\'epeau, R. Jozsa, A. Peres, and W. K. Wootters,
\href{https://doi.org/10.1103/PhysRevLett.70.1895}{\emph{Teleporting an unknown quantum state via dual classical and Einstein--Podolsky--Rosen channels}},
Physical Review Letters \textbf{70} (1993), 1895--1899.

\bibitem[BCC{\etalchar{+}}10]{Berta}
M. Berta, M. Christandl, R. Colbeck, J. M. Renes, and R. Renner,
\href{https://arxiv.org/abs/0909.0950}{\emph{The uncertainty principle in the presence of quantum memory}},
Nature Physics \textbf{6} (2010), 659--662.

\bibitem[BHM{\etalchar{+}}26]{BHMSVY}
A. Bluhm, S. H\"ofer, A. May, M. Stasiuk, P. Verduyn Lunel, and H. Yuen,
\href{https://arxiv.org/abs/2505.23893}{\emph{A complexity theory for non-local quantum computation}},
Quantum \textbf{10} (2026), 2152.

\bibitem[Bog26a]{lower}
K. Bogner,
\href{https://arxiv.org/abs/2608.05775}{\emph{Robust logarithmic entanglement lower bound for $f$-routing}},
arXiv:2608.05775, 2026.

\bibitem[Bog26b]{upper}
K. Bogner,
\href{https://arxiv.org/abs/2611.30947}{\emph{Linear entanglement suffices for $f$-routing}},
arXiv:2611.30947, 2026.

\bibitem[BFSS13]{GH}
H. Buhrman, S. Fehr, C. Schaffner, and F. Speelman,
\href{https://arxiv.org/abs/1109.2563}{\emph{The garden-hose model}},
in \emph{Proceedings of the 4th Conference on Innovations in Theoretical Computer Science},
ACM (2013), 145--158.

\bibitem[CQW26]{CQW}
Y. Cao, H. Qi, and H. Wang,
\href{https://arxiv.org/abs/2612.21418}{\emph{Separating $\mathsf{PH}^{\rm cc}$ from $\mathsf{PSPACE}^{\rm cc}$ via Walsh--Hadamard rigidity}},
arXiv:2612.21418, 2026.

\bibitem[GIKM00]{GIKM}
Y. Gertner, Y. Ishai, E. Kushilevitz, and T. Malkin,
\href{https://doi.org/10.1006/jcss.1999.1689}{\emph{Protecting data privacy in private information retrieval schemes}},
Journal of Computer and System Sciences \textbf{60} (2000), 592--629.

\bibitem[GMOW25]{GMOW}
U. Girish, A. May, L. Orshansky, and C. Waddell,
\href{https://arxiv.org/abs/2505.02939}{\emph{Comparing classical and quantum conditional disclosure of secrets}},
arXiv:2505.02939, 2025.

\bibitem[Gri26]{Grinko}
D. Grinko,
\href{https://hexagonmath.org/2612.00364v1}{\emph{Perfect $f$-routing with polynomial entanglement and communication}},
Hexagon preprint 2612.00364v1, 2026.

\bibitem[HM26]{HM}
A. Hasegawa and R. Mataraarachchi,
\href{https://arxiv.org/abs/2609.24291}{\emph{New lower bounds for CDS and $f$-routing}},
arXiv:2609.24291, 2026.

\bibitem[KT26]{KT}
S. D. Kominers and J. Thaler,
\href{https://hexagonmath.org/2612.01917v1}{\emph{Inner product is outside the communication polynomial hierarchy}},
Hexagon preprint 2612.01917v1, 2026.

\bibitem[May26a]{MayHex}
A. May,
\href{https://hexagonmath.org/2612.00223v1}{\emph{Efficient quantum conditional disclosure of secrets for every function}},
Hexagon preprint 2612.00223v1, 2026.

\bibitem[May26b]{May}
A. May,
\href{https://arxiv.org/abs/2612.12420}{\emph{Conditional disclosure of secrets with polynomial randomness and quantum communication}},
arXiv:2612.12420, 2026.

\bibitem[Ope26]{ATG}
OpenAI,
\href{https://raw.githubusercontent.com/openai/math/main/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{\emph{Arithmetic tensor geometry}},
preprint, 2026.

\bibitem[Wat18]{Wat}
J. Watrous,
\href{https://cs.uwaterloo.ca/~watrous/TQI/}{\emph{The theory of quantum information}},
Cambridge University Press, 2018.

\bibitem[Wil26]{W}
R. Williams,
\href{https://people.csail.mit.edu/rrw/ai-findings/fourier-matrix-rigidity.pdf}{\emph{Communication and circuit complexity consequences of Fourier matrix rigidity}},
manuscript, 2026.

\bibitem[Win16]{Winter}
A. Winter,
\href{https://arxiv.org/abs/1507.07775}{\emph{Tight uniform continuity bounds for quantum entropies: conditional entropy, relative entropy distance and energy constraints}},
Communications in Mathematical Physics \textbf{347} (2016), 291--313.

\end{thebibliography}
\end{document}